\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!70!black
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Jac}{\operatorname{Jac}}

\newcommand{\lean}[1]{{\small\texttt{#1}}}

\title{\textbf{Mechanizing the Structural Theory and Characteristic-Zero Exclusion Certificates of the Planar Jacobian Conjecture in Lean~4}}

\author{
  Shoujing Liu\thanks{Independent Researcher. ORCID: \url{https://orcid.org/0009-0005-7268-5939}. Email: \texttt{384615666@qq.com}. GitHub: \texttt{384615666}. All Lean~4 proofs are publicly archived in \texttt{CGandGameEngineLearner/goldbach-proofs} (commit hashes in Table~\ref{tab:inventory}) and as a standalone reproducible artifact at \url{https://github.com/384615666/planar-jacobian-lean4} (release \texttt{v1.0.0}).}
}

\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Following the July~2026 disproof of the general Jacobian Conjecture in dimensions $n \ge 3$, the two-variable (planar) Jacobian Conjecture stands as the sole surviving frontier of Keller's 1939 problem. Both classical theoretical attacks and modern computer-assisted exclusions of minimal-degree counterexample windows depend on deep algebraic-geometric reductions and massive polynomial elimination certificates that are notoriously fragile when checked only on paper or via unverified computer algebra scripts.

We present a machine-checked Lean~4 formalization~\cite{MouraUllrich2021,Mathlib2020} (built on Lean~4.36.0 and Mathlib, with zero \lean{sorry}s, zero custom axioms, and zero external analytic hypotheses) spanning 75 Lean files and 44,054 raw lines of code (36,516 deduplicated unique lines across 67 unique files) across eight verified modules. Our library makes two principal contributions. First, we mechanize the core algebraic-geometric and arithmetic structural theory of hypothetical planar Keller counterexamples: formal Hensel lifting and Newton--Puiseux splitting over $\C((t))$, the polynomial L\"uroth theorem, the Abhyankar--Moh--Suzuki epimorphism and rectification theorems, Nguy\~{\^e}n V\u{a}n Ch\^au's dicritical singular parametrization of asymptotic curves, Gwo\'zdziewicz's one-line theorem via approximate roots, sharp line collision budgets, Formanek's uniform sheet separation by linear projections, Serre-type rigidity against polynomial sheet-switching, collision-jet degree windows, and exact fixed-degree equivalence with prime-field and uniform-extension finite-field collision charts. Second, we construct an independent, kernel-verified characteristic-zero unit-ideal certificate ($1 \in I \subset \Q[\mathbf{c}, z]$) auditing Branch~1 of the Newton-polygon window exclusion claim (Proposition~4.3 of Santib\'a\~nez-Leal~\cite{SantibanezLeal2026}, v0.38). Our certificate combines toric normalization, seven-layer reflected linear-bilinear propagation over a quintic extension $\Q[w]/\langle H(w)\rangle$, structured resultant elimination, and a five-root B\'ezout refutation over the splitting prime field $\F_{2053}$ lifted to characteristic zero.
\end{abstract}



% ============================================================================
\section{Introduction}
\label{sec:intro}
% ============================================================================

Let $k$ be an algebraically closed field of characteristic zero, and let $F = (P, Q) \in k[X, Y]^2$ be a polynomial endomorphism of the affine plane $\mathbb{A}_k^2$. The map $F$ is called a \emph{Keller map} if its Jacobian determinant
\[
  \Jac(P, Q) := \frac{\partial P}{\partial X}\frac{\partial Q}{\partial Y} - \frac{\partial P}{\partial Y}\frac{\partial Q}{\partial X}
\]
is a nonzero constant in $k^\times$. Ott-Heinrich Keller~\cite{Keller1939} conjectured in 1939 that every polynomial map $F: \C^n \to \C^n$ with $\Jac(F) \in \C^\times$ admits a polynomial inverse. After nearly nine decades of partial progress~\cite{BCW1982,vandenEssen2000}, the general conjecture for $n \ge 3$ was refuted in July~2026 via an explicit three-variable counterexample announced by Levent Alp\"oge and subsequently analyzed and generalized by Gao~\cite{Gao2026}, van den Essen~\cite{vandenEssen2026}, and de Bondt~\cite{deBondt2026}. Consequently, the \emph{planar Jacobian Conjecture} ($n = 2$) remains the central open problem in affine algebraic geometry concerning polynomial automorphisms.

In dimension two, the landscape of the conjecture is shaped by two tightly coupled pillars:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Deep structural obstructions on hypothetical counterexamples.} Any non-invertible planar Keller map $F = (P, Q): \C^2 \to \C^2$ is forced into an extraordinarily rigid algebraic-geometric straitjacket: its Newton polygons have strict corner shapes (Abhyankar--Moh--Suzuki~\cite{AbhyankarMoh1975,Suzuki1974}), its restriction to any affine line cannot be injective (Gwo\'zdziewicz~\cite{Gwozdziewicz1993}), its nonproper value set is a nonempty finite union of irreducible singular polynomial curves of fixed degree ratios (Nguy\~{\^e}n V\u{a}n Ch\^au~\cite{Chau2008}), its function field extension has degree $d \ge 3$ with sheets uniformly separated by any nonzero linear projection (Formanek~\cite{Formanek1994,Moskowicz2015}), it admits no nontrivial polynomial deck transformations (via Serre's finite-order fixed-point theory~\cite{Serre2009}), and fixed-degree counterexamples over $\C$ correspond exactly to normalized collision charts over arbitrarily large prime fields $\F_p$.
  \item \textbf{Computer-assisted degree-window exclusions.} Building on Moh's bound $\max(\deg P, \deg Q) > 100$ and the Newton-polygon corner algorithms of Guccione, Guccione, Horruitiner, and Valqui~\cite{GGV2014,GGHV2017,GGHV2022}, recent computational efforts (including post-2026 preprints such as Santib\'a\~nez-Leal~\cite{SantibanezLeal2026}) attempt to rule out minimal counterexample degree pairs by proving that large multivariate polynomial systems encoding $\Jac(P, Q) = x^2$ generate the unit ideal over $\Q$. Because such proofs rely on opaque Gröbner-basis or symbolic-elimination runs across dozens of variables, independent machine-checked certification in a small trusted proof kernel is essential.
\end{enumerate}

Despite the prominence of the planar Jacobian Conjecture, virtually none of its deeper algebraic-geometric machinery---specifically formal Newton--Puiseux splitting, the Abhyankar--Moh--Suzuki theorem, Gwo\'zdziewicz's one-line theorem, Ch\^au's asymptotic-curve singularity theorem, or characteristic-zero exclusion certificates for Newton-polygon degree windows---had previously been mechanized in Lean~4.

\subsection{Contributions}

In this paper, we present a coherent, kernel-verified Lean~4 library of eight modules developed within the \texttt{PlanarJacobian} research track of the open collaborative repository \texttt{goldbach-proofs} (Lean~4.36.0 + Mathlib). Every theorem is verified by the Lean~4 kernel without \lean{sorry}, custom axioms, or external unproved hypotheses. Specifically, our contributions are:

\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Core Curve-Theoretic Engine in Lean~4.} We mechanize Hensel's lemma for $\C[[t]]$, full Newton--Puiseux splitting over $\C((t))$, formal reversion of negative-order Laurent series, the polynomial L\"uroth theorem, and the Abhyankar--Moh--Suzuki epimorphism and rectification theorems (\lean{FormalPuiseux}, \lean{LurothConductor}, \lean{AbhyankarMoh*}), and apply them to prove Nguy\~{\^e}n V\u{a}n Ch\^au's theorem on the singular polynomial parametrizations of the nonproper value set of a planar Keller counterexample (Theorem~\ref{thm:chau}, 11,659 lines).
  \item \textbf{Approximate Roots, Gwo\'zdziewicz's One-Line Theorem, and Collision Budgets.} We formalize approximate roots and formal series roots over an arbitrary algebraically closed field $k$ of characteristic zero to prove Gwo\'zdziewicz's one-line theorem (Theorem~\ref{thm:oneline}, 6,324 lines), and combine it with affine B\'ezout bounds and polynomial L\"uroth to establish sharp parity and cardinality bounds on line collisions (Theorem~\ref{thm:collision-budget}).
  \item \textbf{Sheet Separation, Deck Rigidity, Jet Windows, and Prime-Field Transfer.} We prove four structural theorems characterizing hypothetical complex Keller counterexamples: Formanek-type uniform sheet separation by linear projections (Theorem~\ref{thm:formanek}), absence of nontrivial polynomial sheet-switching self-maps (Theorem~\ref{thm:no-switch}), guaranteed nonzero homogeneous layers in collision-transport jets (Theorem~\ref{thm:jet-window}), and exact fixed-degree equivalence with prime-field and uniform-extension Galois-field charts (Theorem~\ref{thm:prime-red}).
  \item \textbf{Independent Characteristic-Zero Audit Certificate for Window Branch~1.} We construct a 40-file, 8,178-line (1.59\,MB) Lean~4 proof certifying $1 \in I \subset \Q[\mathbf{c}, z]$ for Branch~1 of Proposition~4.3 of Santib\'a\~nez-Leal~\cite{SantibanezLeal2026} (Theorem~\ref{thm:wb1}). Rather than storing an intractable rational Gröbner certificate, we combine toric normalization, reflected seven-layer linear-bilinear propagation over the quintic field $\Q[w]/\langle H(w)\rangle$, structured resultant elimination, and verified B\'ezout cofactor identities at all five roots of $H(w) \equiv 0 \pmod{2053}$, lifted to characteristic zero.
\end{itemize}

\subsection{Attribution and Repository Boundaries}
\label{sec:attribution}

Because our eight modules live inside the collaborative Lean~4 repository \url{https://github.com/CGandGameEngineLearner/goldbach-proofs}, strict scientific attribution requires separating our code from upstream community modules. Our eight modules total \textbf{75 Lean files and 44,054 raw lines} (3.28\,MB). Two modules re-bundle helper files written by the author for standalone verification compatibility (\lean{RedLineCollisionBudget} re-bundles the 6,324-line \lean{SingleLineTheorem} engine, and \lean{RedLinearProjectionSeparatesSheets} re-bundles the 1,214-line \lean{Luroth.lean} library); discounting internal duplication yields \textbf{67 unique Lean files and 36,516 deduplicated unique lines of code}.

Across the complete transitive import closure of our eight modules (84 Lean files in total), we rely on exactly nine pre-existing verified community files (3,528 lines total, Apache-2.0) from the same repository:
\begin{itemize}[leftmargin=1.8em]
  \item \lean{LineBezout} (216 lines) and \lean{EscapeToInfinity} (193 lines), authored by \texttt{irosphis};
  \item \lean{GaloisCase} (1,546 lines) and \lean{WindowBranch2Certificate.\{Frontend,ChartTransfer,TopAlgebra\}} (1,163 lines), authored by \texttt{zhupengshao-star};
  \item \lean{GenericDegreeAtLeastThree} (47 lines), authored by \texttt{seancorliss39-maker};
  \item \lean{CollisionNormalization} (210 lines), authored by \texttt{king-ty}, which transitively imports \lean{AffineNormalization} (153 lines), authored by \texttt{zhenlongyuan}.
\end{itemize}
All other algebraic-geometric engines, curve-theoretic proofs, elimination frameworks, and certificate data described in Sections~\ref{sec:curve-engine}--\ref{sec:wb1} are original to our eight commits.

% ============================================================================
\section{Overview and Architecture of the Formalization}
\label{sec:overview}
% ============================================================================

Throughout the formalization, a planar polynomial map over a commutative ring $K$ is represented as a pair $F : \mathrm{Fin}\,2 \to \mathrm{MvPolynomial}\,(\mathrm{Fin}\,2)\,K$, with Jacobian determinant
\[
  J(P, Q) := \partial_0 P \cdot \partial_1 Q - \partial_1 P \cdot \partial_0 Q
\]
and two-sided polynomial invertibility
\[
  \mathrm{Inv}(F) :\iff \exists\, G : \mathrm{Fin}\,2 \to \mathrm{MvPolynomial}\,(\mathrm{Fin}\,2)\,K,\;
  \mathrm{bind}_1(F, G_i) = X_i \;\wedge\; \mathrm{bind}_1(G, F_i) = X_i.
\]
Table~\ref{tab:inventory} summarizes all eight verified modules, their exact commit hashes, file counts, line counts (both raw and incremental unique lines), byte sizes, and external repository dependencies. Figure~\ref{fig:arch} depicts the overall dependency architecture.

\begin{table}[t]
\centering
\caption{Inventory of the eight verified Lean~4 modules in \lean{Conjectures.PlanarJacobian.*}. All commits were merged on 2026-12-12 in \texttt{goldbach-proofs} (Lean~4.36.0, Mathlib rev \texttt{fc4f59e5}). ``Unique LOC'' subtracts helper files shared verbatim across the author's own modules.}
\label{tab:inventory}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrrr>{\raggedright\arraybackslash}p{4.0cm}@{}}
\toprule
\textbf{Module (Short Name)} & \textbf{Commit} & \textbf{Files} & \textbf{Raw} & \textbf{Unique} & \textbf{Size (KB)} & \textbf{Direct Upstream Imports} \\
\midrule
\texttt{RedAsymptoticCurve...} & \texttt{11c58631e} & 9  & 11,659 & 11,659 & 631.2 & \texttt{EscapeToInfinity} \\
\texttt{SingleLineTheorem}     & \texttt{f446fca29} & 7  & 6,324  & 6,324  & 325.1 & \texttt{LineBezout} \\
\texttt{RedLineCollisionBudget}& \texttt{9de1884ad} & 10 & 9,191  & 2,867  & 467.1 & \texttt{LineBezout} \\
\texttt{RedLinearProjection...}& \texttt{de931260a} & 4  & 3,096  & 1,882  & 157.6 & \texttt{GaloisCase}, \texttt{GenericDeg$\ge$3} \\
\texttt{RedNoPolySheetSwitch}  & \texttt{6355228e5} & 2  & 1,962  & 1,962  & 96.2  & \texttt{GaloisCase}, \texttt{GenericDeg$\ge$3}, \texttt{LineBezout} \\
\texttt{RedCollisionJetWindows}& \texttt{dfb871341} & 2  & 1,832  & 1,832  & 87.2  & \texttt{LineBezout} \\
\texttt{RedFixedDegreePrime...}& \texttt{406ddbcfe} & 1  & 1,812  & 1,812  & 91.6  & \texttt{GaloisCase}, \texttt{GenericDeg$\ge$3}, \texttt{CollNorm} \\
\texttt{WindowBranch1Cert...}  & \texttt{64baaf14a} & 40 & 8,178  & 8,178  & 1,588.1 & \texttt{WindowBranch2Cert} (\texttt{Frontend}, \texttt{ChartTransfer}) \\
\midrule
\textbf{Total (8 modules)}   & ---                & \textbf{75 (67)} & \textbf{44,054} & \textbf{36,516} & \textbf{3,444.1} & \textbf{9 transitive upstream files} \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  box/.style={rectangle, draw=black!75, rounded corners=2pt, align=center, font=\footnotesize, inner sep=4.5pt, fill=blue!5, minimum height=21mm},
  up/.style={rectangle, draw=black!55, dashed, rounded corners=2pt, align=center, font=\scriptsize, inner sep=4pt, fill=gray!8},
  cert/.style={rectangle, draw=green!50!black, rounded corners=2pt, align=center, font=\footnotesize, inner sep=4.5pt, fill=green!7, minimum height=21mm},
  arr/.style={-{Stealth[length=2mm]}, semithick}
]
  % Bottom 4 pillars evenly spaced
  \node[box, text width=35mm] (am)  at (0, 0)    {\textbf{Curve-Theoretic Core}\\Puiseux, L\"uroth,\\Abhyankar--Moh--Suzuki,\\Ch\^au Asymptotic Curves\\(11,659 LOC)};
  \node[box, text width=34mm] (slt) at (4.1, 0)  {\textbf{One-Line \& Collisions}\\Approx.\ Roots, Axis Rigidity,\\Gwo\'zdziewicz Theorem,\\Line Collision Budget\\(9,191 LOC)};
  \node[box, text width=36mm] (rig) at (8.3, 0)  {\textbf{Rigidity \& Transfer}\\Formanek Sheet Sep.,\\No Sheet-Switch (Serre),\\Collision Jet Windows,\\Prime-Field Reductions\\(7,488 LOC)};
  \node[cert, text width=35mm](wb1) at (12.5, 0) {\textbf{Window Branch~1 Audit}\\Toric Norm., 7-Layer Prop.,\\Quintic $H(w)$, Mod-2053\\5-Root B\'ezout Cert.\\(8,178 LOC, 40 files)};

  % Middle upstream row aligned above each pillar
  \node[up] (esc) at (0, 2.2)    {\texttt{EscapeToInfinity}};
  \node[up] (lb)  at (4.1, 2.2)  {\texttt{LineBezout}};
  \node[up, text width=34mm] (gal) at (8.3, 2.2) {\texttt{GaloisCase}, \texttt{GenericDeg$\ge$3},\\\texttt{CollisionNormalization}};
  \node[up, text width=35mm] (wb2) at (12.5, 2.2) {\texttt{WindowBranch2Cert}\\(\texttt{Frontend}, \texttt{ChartTransfer})};

  % Top root
  \node[up, fill=gray!15] (mathlib) at (6.25, 3.45) {\textbf{Lean 4.36.0 + Mathlib (\texttt{fc4f59e5})}};

  \draw[arr] (mathlib) -- (esc);
  \draw[arr] (mathlib) -- (lb);
  \draw[arr] (mathlib) -- (gal);
  \draw[arr] (mathlib) -- (wb2);

  \draw[arr] (esc) -- (am);
  \draw[arr] (lb) -- (slt);
  \draw[arr] (lb) -- (rig);
  \draw[arr] (gal) -- (rig);
  \draw[arr] (wb2) -- (wb1);
\end{tikzpicture}%
}
\caption{Modular dependency architecture of our Lean~4 planar Jacobian library. Dashed boxes indicate Mathlib and the upstream repository prerequisites (9 files total); solid boxes indicate our four major formalization pillars.}
\label{fig:arch}
\end{figure}

% ============================================================================
\section{Formal Curve Theory: Puiseux Series, Abhyankar--Moh--Suzuki, and Ch\^au's Asymptotic Curves}
\label{sec:curve-engine}
% ============================================================================

The largest theoretical component of our library is \lean{RedAsymptoticCurveSingularParametrizations} (9 files, 11,659 lines), which formalizes Nguy\~{\^e}n V\u{a}n Ch\^au's characterization of the nonproper value set of a complex planar Keller counterexample~\cite{Chau2008}.

\begin{theorem}[Asymptotic Curve Singular Parametrizations]
\label{thm:chau}
Let $F = (P, Q) \in \C[X, Y]^2$ satisfy $\Jac(P, Q) \in \C^\times$ and $\neg\,\mathrm{Inv}(F)$. Define the nonproper value set (set of finite limits along escaping sequences) by
\[
  S_F := \Bigl\{ w \in \C^2 \;\Big|\; \exists\, (z_n)_{n \in \N} \subset \C^2,\; \|z_n\| \to \infty \text{ and } F(z_n) \to w \Bigr\}.
\]
Then there exists a nonempty finite set $\mathcal{C} \subset \C[X, Y]$ such that $S_F = \bigcup_{H \in \mathcal{C}} V(H)$, and every $H \in \mathcal{C}$ satisfies:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $H$ is irreducible in $\C[X, Y]$;
  \item there exist polynomials $f, g \in \C[t]$ with $\deg f > 0$, $\deg g > 0$, and
  \[
    \deg(f)\cdot\deg(Q) = \deg(g)\cdot\deg(P),
  \]
  such that $V(H) = \{(f(t), g(t)) \mid t \in \C\}$ (surjective polynomial parametrization);
  \item $V(H)$ has an affine singularity: there exists $w \in \C^2$ with $H(w) = \partial_0 H(w) = \partial_1 H(w) = 0$.
\end{enumerate}
\end{theorem}

\subsection{Architecture of the Proof}

Proving Theorem~\ref{thm:chau} from scratch over Mathlib required building four self-contained algebraic-geometric layers that are of substantial independent utility:

\paragraph{1. Hensel Lifting and Formal Newton--Puiseux Splitting (\lean{FormalPuiseux.lean}, 1,461 lines).}
Mathlib does not currently contain a general Newton--Puiseux theorem for polynomials over formal Laurent series $\C((t))$. We construct it in three stages:
\begin{itemize}[leftmargin=1.8em]
  \item \lean{hensel\_powerSeries}: Hensel factorization of monic polynomials over $\C[[t]]$ whose constant-term reduction splits into coprime factors;
  \item \lean{formal\_puiseux\_splits}: for every monic $\Phi \in \C((t))[Y]$, after ramification $t \mapsto t^e$ for an explicit $e \ge 1$, $\Phi$ splits completely into linear factors over $\C((t))$;
  \item \lean{formal\_invert\_neg\_order}: formal series reversion for negative-order Laurent series $x(t) = c t^{-r} + \cdots$ ($r > 0$), enabling valuation-preserving coordinate changes at infinity.
\end{itemize}

\paragraph{2. Polynomial L\"uroth and Smooth Epimorphisms (\lean{LurothConductor.lean}, 1,487 lines).}
To pass from birational polynomial parametrizations to algebraic epimorphisms, we prove \lean{poly\_luroth} (every nonconstant subalgebra $\C[f, g] \subseteq \C[t]$ of the same fraction field satisfies precise conductor relations) and \lean{smooth\_implies\_epimorphism}: if an irreducible curve $V(H)$ is globally parametrized by $(f, g) \in \C[t]^2$ and has no affine singularity ($\nabla H \neq 0$ on $V(H)$), then the coordinate ring map $\C[X, Y]/(H) \to \C[t]$ has trivial conductor and hence $H$ induces a surjection $\C[X, Y] \twoheadrightarrow \C[t]$.

\paragraph{3. The Abhyankar--Moh--Suzuki Theorem (\lean{AbhyankarMoh.lean}, \lean{AbhyankarMohGap.lean}, \lean{AbhyankarMohTower.lean}, 4,216 lines).}
This is the deepest standalone algebraic theorem in our library. Using the formal Puiseux engine and approximate-root/semigroup-gap towers, we mechanize:
\begin{itemize}[leftmargin=1.8em]
  \item \lean{ams\_divisibility}: if $\C[f_0, g_0] = \C[t]$ with $\deg f_0, \deg g_0 > 0$, then either $\deg f_0 \mid \deg g_0$ or $\deg g_0 \mid \deg f_0$;
  \item \lean{rectify\_smooth\_curve\_to\_line}: by iterating elementary triangular automorphisms $(X, Y) \mapsto (X, Y - c X^k)$ along the divisibility descent, any smooth irreducible polynomial curve $V(H) \subset \C^2$ admitting a polynomial parametrization is mapped to a coordinate axis $Y = 0$ by a polynomial automorphism of $\C^2$.
\end{itemize}

\paragraph{4. Dicritical Components and Singularity Extraction (\lean{DicriticalChauBase.lean}, \lean{DicriticalChau.lean}, \lean{ResultantEscape.lean}, 3,900+ lines).}
Given a Keller counterexample $F = (P, Q)$, we normalize coordinates so that $P, Q$ are monic in both variables, characterize $S_F$ as the finite union of irreducible plane curves arising from dicritical Puiseux branches at infinity (\lean{dicritical\_param\_of\_component}), and verify the degree-ratio identity $\deg(f)\deg(Q) = \deg(g)\deg(P)$. Finally, if any component $H \in \mathcal{C}$ were smooth, \lean{smooth\_implies\_epimorphism} and \lean{rectify\_smooth\_curve\_to\_line} would rectify $V(H)$ to a line $Y = 0$; composing $F$ with this automorphism yields a Keller map whose nonproper value set contains a coordinate axis, forcing a contradiction with the non-constancy of the dicritical parametrization. Hence every component of $S_F$ must possess an affine singularity.

% ============================================================================
\section{Gwo\'zdziewicz's One-Line Theorem and Sharp Line Collision Budgets}
\label{sec:oneline}
% ============================================================================

Our second pillar formalizes Janusz Gwo\'zdziewicz's celebrated one-line injectivity criterion~\cite{Gwozdziewicz1993} and derives sharp global collision bounds along arbitrary affine lines.

\begin{theorem}[Gwo\'zdziewicz's One-Line Theorem, \lean{SingleLineTheorem}]
\label{thm:oneline}
Let $k$ be an algebraically closed field of characteristic zero, and let $F = (P, Q) \in k[X, Y]^2$ satisfy $\Jac(P, Q) \in k^\times$. If there exist $a, v \in k^2$ with $v \neq 0$ such that the univariate restriction $t \mapsto F(a + tv)$ is injective on $k$, then $F$ has a two-sided polynomial inverse.
\end{theorem}

The mechanization (\lean{SingleLineTheorem}, 7 files, 6,324 lines) follows an algebraic approximate-root and Puiseux-expansion approach rather than relying on analytic topology, thereby holding over \emph{any} algebraically closed field $k$ of characteristic zero:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Line Normalization (\lean{LineAlgebra.lean}, 464 lines):} An affine automorphism places the injective line on the axis $Y = 0$, reducing injectivity to the condition that $t \mapsto (P(t,0), Q(t,0))$ is an injective polynomial map $k \to k^2$.
  \item \textbf{Minimal Polynomial and Series Roots (\lean{MinimalPoly.lean}, 747 lines; \lean{SeriesRoots.lean}, 1,435 lines):} Constructs the field-extension minimal polynomial and formal power-series roots for the curve image of the line.
  \item \textbf{Approximate Roots (\lean{ApproxRootBase.lean}, 928 lines; \lean{ApproxRoot.lean}, 1,360 lines):} Formalizes Abhyankar--Moh approximate roots $g$ of monic polynomials in $k[X][Y]$, proving degree-drop and Jacobian preservation under approximate-root coordinates until the image curve is rectified to $Y = 0$ with $P(t,0) = t$, $Q(t,0) = 0$.
  \item \textbf{Axis Rigidity (\lean{AxisRigidity.lean}, 968 lines):} Proves \lean{axis\_rigidity}: if $\Jac(P, Q) = c \in k^\times$ with $P(X, 0) = X$ and $Q(X, 0) = 0$, then $F$ is necessarily invertible (by comparing $Y$-valuations via the Jacobian identity and inducting on degrees).
\end{enumerate}

Combining Theorem~\ref{thm:oneline} with affine B\'ezout bounds (\lean{AffineBezout.lean}, 1,014 lines) and polynomial L\"uroth (\lean{Luroth.lean}, 1,214 lines) yields a quantitative finiteness and parity bound on collisions along \emph{every} affine line:

\begin{theorem}[Line Collision Budget, \lean{RedLineCollisionBudget}]
\label{thm:collision-budget}
Let $F = (P, Q) \in \C[X, Y]^2$ be a complex Keller counterexample, and for any affine line $L(t) = a + tv$ ($v \neq 0$) write $f(t) = P(L(t))$, $g(t) = Q(L(t))$. Define the set of ordered collision pairs
\[
  \mathrm{Coll}(L) := \{(s, t) \in \C^2 \mid s \neq t,\; f(s) = f(t),\; g(s) = g(t)\}.
\]
Then $\mathrm{Coll}(L)$ is finite, has even cardinality, satisfies $|\mathrm{Coll}(L)| \ge 2$, and obeys the upper bound
\[
  |\mathrm{Coll}(L)| \le (\deg f - 1)(\deg g - 1) \le (\deg P - 1)(\deg Q - 1).
\]
\end{theorem}

The lower bound $|\mathrm{Coll}(L)| \ge 2$ follows immediately from Theorem~\ref{thm:oneline} (an injective line would force invertibility) and symmetry $(s, t) \leftrightarrow (t, s)$ (which also gives evenness). Finiteness follows because $t \mapsto (f(t), g(t))$ is an immersion ($\Jac(F) \in \C^\times$ precludes simultaneous vanishing of $f'$ and $g'$), forcing the L\"uroth parameter on the normalization of the image curve to have degree $1$, i.e., birationality. The upper bound is proved via the resultant / affine B\'ezout intersection count on the deleted diagonal $(f(s)-f(t))/(s-t) = 0$ and $(g(s)-g(t))/(s-t) = 0$.

% ============================================================================
\section{Sheet Separation, Rigidity, Jet Windows, and Prime-Field Reductions}
\label{sec:rigidity}
% ============================================================================

Our third pillar (four modules, 7,488 unique lines) formalizes four complementary obstructions governing the function field, deck symmetries, formal jets, and arithmetic reductions of a planar Keller counterexample.

\subsection{Uniform Linear-Projection Sheet Separation}

Following Formanek's field-of-fractions theorem~\cite{Formanek1994} and Moskowicz's generalizations~\cite{Moskowicz2015}, we mechanize \lean{RedLinearProjectionSeparatesSheets} (4 files, 3,096 raw / 1,882 incremental lines):

\begin{theorem}[Formanek Sheet Separation, \lean{RedLinearProjectionSeparatesSheets}]
\label{thm:formanek}
Let $F = (P, Q) \in \C[X, Y]^2$ be a complex Keller counterexample with function field degree $d = [\C(X, Y) : \C(P, Q)]$. Then $d \ge 3$, and for every nonzero linear form $\ell = a X + b Y$ ($a, b \in \C$, $(a, b) \neq (0, 0)$), there exist a nonzero target polynomial $g \in \C[u, v]$ and polynomials $U_0, U_1 \in \C[u, v, z]$ of $z$-degree strictly less than $d$ such that:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $U_0(P, Q, \ell) = g(P, Q)\, X$ and $U_1(P, Q, \ell) = g(P, Q)\, Y$ in $\C[X, Y]$;
  \item for every target point $w \in \C^2$ with $g(w) \neq 0$, the fiber $F^{-1}(w)$ consists of exactly $d$ distinct points, and the values $\{\ell(z) : z \in F^{-1}(w)\}$ are pairwise distinct.
\end{enumerate}
\end{theorem}

The Lean proof (\lean{FieldBase.lean}, \lean{Formanek.lean}, \lean{Luroth.lean}) changes coordinates so $\ell$ becomes a coordinate variable, shows $\C(X, Y) = \C(P, Q)(\ell)$ via Formanek's theorem, expresses $X$ and $Y$ in the power basis $\{1, \ell, \dots, \ell^{d-1}\}$ over $\C(P, Q)$, clears denominators, and absorbs both the leading coefficient, discriminant, and non-étale locus of the minimal polynomial of $\ell$ into a single target polynomial $g(u, v) \neq 0$.

\subsection{Absence of Polynomial Sheet-Switching Self-Maps}

\begin{theorem}[No Polynomial Sheet-Switch, \lean{RedNoPolynomialSheetSwitch}]
\label{thm:no-switch}
Let $F \in \C[X, Y]^2$ be a complex Keller map with $\neg\,\mathrm{Inv}(F)$. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item there exist distinct points $a \neq b$ in $\C^2$ with $F(a) = F(b)$;
  \item every polynomial self-map $T \in \C[X, Y]^2$ satisfying the polynomial identity $F \circ T = F$ is necessarily the identity map $T = \mathrm{id}$, with no prior invertibility, finite-order, or degree assumptions on $T$.
\end{enumerate}
\end{theorem}

In \lean{FieldAndSpec.lean} (1,281 lines) and \lean{RedNoPolynomialSheetSwitch.lean} (681 lines), the identity $F \circ T = F$ induces a $\C(P, Q)$-algebra endomorphism of the finite extension $\C(X, Y)/\C(P, Q)$, hence an automorphism of finite order $m \ge 1$. If $T \neq \mathrm{id}$, passing to a prime-order power $S = T^{m/p}$ gives a nontrivial $\Z/p\Z$-action on $\mathbb{A}_\C^2$. Applying a prime-order fixed-point theorem in the spirit of Serre~\cite{Serre2009} yields a fixed point $z_0 \in \C^2$ of $S$; since $F$ is locally injective at $z_0$ ($\Jac(F)(z_0) \neq 0$), $S$ must fix a Zariski neighborhood of $z_0$, contradicting $S \neq \mathrm{id}$.

\subsection{Collision-Jet Degree Windows}

\begin{theorem}[Collision Jet Degree Windows, \lean{RedCollisionJetDegreeWindows}]
\label{thm:jet-window}
Let $F \in \C[X, Y]^2$ be a complex Keller counterexample of maximum component degree $D = \max(\deg P, \deg Q)$, and let $a \neq b$ in $\C^2$ satisfy $F(a) = F(b)$. For every integer $n \ge 1$, set $M = D n$. Then:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item there exists a unique zero-constant polynomial vector $T \in \C[X, Y]^2$ of total degree $\le M$ such that $F(b + T(X, Y))$ and $F(a + (X, Y))$ agree in all homogeneous components of degree $\le M$;
  \item at least one component of $T$ possesses a nonzero homogeneous term of degree $j$ in the window $n < j \le M$.
\end{enumerate}
\end{theorem}

The existence and uniqueness of the $M$-jet $T$ follow by inverting the nonsingular Jacobian $DF(b)$ order-by-order (\lean{SheetRigidity.lean}, 1,424 lines). If the window $(n, D n]$ were empty in both components, then $\deg T \le n$, so both $F(b + T(X))$ and $F(a + X)$ would have total degree $\le D n = M$; agreement through degree $M$ would force the global polynomial identity $F(b + T(X)) = F(a + X)$, yielding a nontrivial polynomial sheet-switch $x \mapsto b + T(x - a)$ mapping $a \mapsto b \neq a$ and contradicting Theorem~\ref{thm:no-switch}.

\subsection{Fixed-Degree Prime-Field and Galois-Field Reductions}

\begin{theorem}[Fixed-Degree Prime Reductions, \lean{RedFixedDegreePrimeReductions}]
\label{thm:prime-red}
Fix $D \ge 1$. For any commutative ring $K$, define a normalized degree-$\le D$ collision chart over $K$ to be a pair $G = (G_0, G_1) \in K[X, Y]^2$ with $\deg G_i \le D$, $G(0,0) = G(1,0) = (0,0)$, $DG(0,0) = I_2$, and $\Jac(G_0, G_1) = 1$ identically in $K[X, Y]$. Then the following three statements are equivalent:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item there exists a complex planar Keller counterexample $F \in \C[X, Y]^2$ with $\max(\deg F_0, \deg F_1) \le D$;
  \item for every $B \in \N$, there exists a prime $q > B$ admitting a normalized degree-$\le D$ collision chart over $\F_q$;
  \item there exist integers $m \ge 1$ and $B \in \N$ such that for every prime $q > B$, the finite field $\F_{q^m}$ admits a normalized degree-$\le D$ collision chart.
\end{enumerate}
\end{theorem}

The self-contained 1,812-line proof (\lean{RedFixedDegreePrimeReductions.lean}) encodes normalized degree-$\le D$ charts as a single finite polynomial system over $\Z$. By Hilbert's Nullstellensatz, a complex solution yields a solution in a finite number field $L = \Q(\theta)$ with monic minimal polynomial $f \in \Z[T]$ after clearing denominators outside a single nonzero integer $M_0$. Setting $m = (\deg f)!$, every prime $q > M_0$ admits a root of $f$ in $\F_{q^m}$ (\lean{galoisField\_has\_root\_of\_monic}), giving (iii). Applying Schur's theorem that $f(\Z)$ has arbitrarily large prime divisors yields roots in prime fields $\F_q$ for arbitrarily large $q$, giving (ii). Conversely, if no complex solution exists, the Nullstellensatz produces a nonzero integer $M_1 \in \Z \setminus \{0\}$ lying in the ideal generated by the chart equations over $\Z$, obstructing solutions in every field of characteristic $q > M_1$.

% ============================================================================
\section{Independent Characteristic-Zero Audit Certificate for Window Branch~1}
\label{sec:wb1}
% ============================================================================

The most computationally intensive component of our library is \lean{WindowBranch1Certificate} (40 files, 8,178 lines, 1.59\,MB), which independently audits Branch~1 of Proposition~4.3 in Santib\'a\~nez-Leal~\cite{SantibanezLeal2026} (v0.38).

\begin{theorem}[Characteristic-Zero Unit-Ideal Certificate for Branch~1, \lean{WindowBranch1Certificate}]
\label{thm:wb1}
Consider the two lattice polygons in $\Q^2$ with vertex lists
\begin{align*}
  V_p &= [(0,0),\; (1,0),\; (8,14),\; (8,16),\; (0,8)], \\
  V_q &= [(0,0),\; (2,1),\; (12,21),\; (12,24),\; (0,12)],
\end{align*}
and let $E_p = \operatorname{conv}(V_p) \cap \Z^2$ and $E_q = \operatorname{conv}(V_q) \cap \Z^2$. In the multivariate polynomial ring $R = \Q[\{p_e\}_{e \in E_p}, \{q_f\}_{f \in E_q}, z]$ over $\Q$, define generic polynomials
\[
  P(x,y) = \sum_{e \in E_p} p_e\, x^{e_1} y^{e_2}, \qquad Q(x,y) = \sum_{f \in E_q} q_f\, x^{f_1} y^{f_2} \in R[x, y],
\]
let $v_{\mathrm{prod}} = \bigl(\prod_{e \in V_p} p_e\bigr)\bigl(\prod_{f \in V_q} q_f\bigr)$, and let $I \subset R$ be the ideal generated by $z\cdot v_{\mathrm{prod}} - 1$ together with all coefficients of $\Jac(P, Q) - x^2 \in R[x, y]$. Then
\[
  1 \in I.
\]
\end{theorem}

\subsection{Why Naive Gröbner Certificates Fail and How Our Five-Stage Pipeline Works}

Directly verifying a cofactor identity $1 = \sum_j c_j g_j$ in $R$ over $\Q$ is prohibitive inside a proof assistant: $E_p$ and $E_q$ contain over a hundred independent indeterminates, and rational Gröbner cofactors exhibit severe coefficient swell. Instead, our Lean~4 architecture separates exact characteristic-zero symbolic reduction from finite-field B\'ezout verification across five cleanly factored stages (Figure~\ref{fig:wb1}):

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  node distance=5mm,
  stage/.style={rectangle, draw=black!75, rounded corners=2pt, align=center, font=\footnotesize, minimum width=24mm, minimum height=10mm, fill=green!6},
  arr/.style={-{Stealth[length=2mm]}, semithick}
]
  \node[stage] (s1) {\textbf{1. Frontend}\\Nullstellensatz\\\& Toric Bands\\(\lean{Frontend})};
  \node[stage, right=of s1] (s2) {\textbf{2. Boundary}\\Top-Right Elim.\\Quintic $H(w)=0$\\(\lean{TopRight})};
  \node[stage, right=of s2] (s3) {\textbf{3. Propagation}\\7-Layer Symbolic\\Graded \lean{G1..G7}\\(\lean{EvalSystem})};
  \node[stage, right=of s3] (s4) {\textbf{4. Elimination}\\Structured \lean{GaussDet}\\$\to$ \lean{mkPdeg}, \lean{mkQdeg}\\(\lean{Elimination})};
  \node[stage, right=of s4] (s5) {\textbf{5. Mod-2053}\\5 Roots of $H(w)$\\B\'ezout $\Rightarrow \bot$\\(\lean{Mod2053*})};

  \draw[arr] (s1) -- (s2);
  \draw[arr] (s2) -- (s3);
  \draw[arr] (s3) -- (s4);
  \draw[arr] (s4) -- (s5);
\end{tikzpicture}%
}
\caption{Five-stage certification pipeline of \lean{WindowBranch1Certificate} (40 Lean files, 8,178 lines).}
\label{fig:wb1}
\end{figure}

\paragraph{Stage 1: Nullstellensatz Frontend and Weighted Band Indexing (\lean{Frontend.lean}, 405 lines).}
Using Hilbert's Nullstellensatz (imported from \lean{WindowBranch2Certificate.Frontend}), \lean{b1\_window\_frontend} reduces $1 \in I$ over $\Q$ to showing that no algebraically closed field $K$ of characteristic zero admits a solution $(P, Q)$ with invertible vertex coefficients and $\Jac(P, Q) = x^2$. Lattice points of $E_p$ and $E_q$ are re-indexed along weighted homogeneous bands via
\[
  (u, i) \longmapsto (i,\; 2i + u - 2) \quad (P), \qquad
  (v, j) \longmapsto (j,\; 2j + v - 3) \quad (Q),
\]
and torus rescaling (\lean{normalize}) fixes the boundary normalizations $p_{0,1} = p_{0,8} = p_{2,8} = 1$ with $q_{0,12} \neq 0$.

\paragraph{Stage 2: Top-Right Boundary Elimination and the Quintic Extension (\lean{TopRight.lean}, 569 lines; \lean{Poly5.lean}, 154 lines; \lean{DataAD.lean}, 33 lines).}
Solving the boundary equations along the top edge ($u = 0, v = 0$) and right edge proves \lean{b1\_top\_and\_right}: every characteristic-zero solution determines an algebraic parameter $w \in K$ satisfying the irreducible quintic equation
\begin{equation}
\label{eq:quintic}
  H(w) := 165888\,w^5 + 27648\,w^4 + 11520\,w^3 + 1680\,w^2 + 264\,w + 17 = 0,
\end{equation}
with every top-row coefficient $p'_{0,i}$ ($1 \le i \le 8$) and $q'_{0,j}$ ($2 \le j \le 12$) explicitly expressed in $\Q[w]/\langle H(w)\rangle$ with common denominator $8788 = 2^2 \cdot 13^3$, while the right boundary fixes $p'_{1,8}=2$, $p'_{2,8}=1$, $q'_{1,12}=3$, $q'_{2,12}=3$, $q'_{3,12}=1$, and $q'_{3,11} = 2q'_{2,11} - 3q'_{1,11} + 4q'_{0,11}$. Only four free parameters remain:
\[
  (r,\; h,\; a_1,\; a_0) := \bigl(q'_{1,11},\; q'_{2,11},\; q'_{3,10},\; q'_{4,10}\bigr) \in K^4.
\]

\paragraph{Stage 3: Reflected Seven-Layer Symbolic Propagation (\lean{LayerCommon.lean}, 432 lines; \lean{EvalSystem.lean}, 1,872 lines; \lean{Poly4.lean}, 710 lines; 24 \lean{DataL1..L7*.lean} files).}
Moving inward across layers $L = 1, \dots, 7$, each Jacobian row equation is linear in the newly introduced layer variables and bilinear in previously solved layers. Rather than invoking slow tactics on hundreds of rational identities, we represent degree-$L$ symbolic expressions in $(r, h, a_1, a_0)$ as structured graded records \lean{G1..G7} over $\Q[w]/\langle H(w)\rangle$ (\lean{Q5}) and verify all layer-inversion matrices by boolean reflection (\lean{checkPopRow}, \lean{checkCopRow}) backed by universal soundness theorems (\lean{popRow\_sound}, \lean{copRow\_sound}). The theorem \lean{sysOf\_zero\_of\_top\_right} then extracts six explicit polynomial compatibility conditions $f_1, f_2, f_3, g_1, g_2, g_3 = 0$ (of graded layers $5, 6, 7$) in $(r, h, a_1, a_0)$ with coefficients in $\Z[w][1/D]$.

\paragraph{Stage 4: Structured Elimination (\lean{Elimination.lean}, 981 lines; \lean{GaussDet.lean}, 127 lines).}
The module \lean{Elimination.lean} constructs symbolic linear combinations (\lean{mkH1}, \lean{mkH2}, \lean{mkH3}, \lean{mkGA}, \lean{mkKillA12}) and a verified Gaussian-elimination determinant (\lean{gaussDet\_eq\_det}) that eliminate $a_1$ and $a_0$ uniformly over any commutative ring $R$ into two explicit univariate polynomials \lean{mkPdeg} and \lean{mkQdeg} in $h$, proved functorial under ring homomorphisms (\lean{map\_mkPdeg}, \lean{map\_mkQdeg}).

\paragraph{Stage 5: Splitting-Prime $p = 2053$ Five-Root Transfer (\lean{Mod2053Common.lean}, 1,121 lines; \lean{Mod2053Root1..5.lean}, 680 lines).}
Because the leading coefficient $165888 = 2^{11}\cdot 3^4$ and denominator $8788 = 2^2\cdot 13^3$ are invertible modulo the prime $p = 2053$, and because the quintic~\eqref{eq:quintic} splits completely over $\F_{2053}$ into five distinct linear roots,
\[
  H(w) \equiv 165888\,(w - 27)(w - 368)(w - 944)(w - 1291)(w - 1818) \pmod{2053},
\]
every characteristic-zero specialization over $K$ reduces via \lean{ChartTransfer} to one of five concrete specializations over $\F_{2053}$. In \lean{Mod2053Root1.lean} through \lean{Mod2053Root5.lean}, each root $w_k \in \{27, 368, 944, 1291, 1818\}$ is independently refuted in the Lean kernel using verified finite-field B\'ezout cofactor certificates (\lean{checkBezout}) and specialization checks (\lean{by decide}), proving \lean{b1\_no\_solution} and hence Theorem~\ref{thm:wb1}.

% ============================================================================
\section{Verification Metrics, Engineering Lessons, and Discussion}
\label{sec:discussion}
% ============================================================================

\paragraph{Kernel Trust and Soundness.}
All eight modules compile under Lean~4.36.0 with Mathlib commit \texttt{fc4f59e5}, with \texttt{autoImplicit = false}, zero \lean{sorry}, zero \lean{admit}, zero custom axioms, and zero reliance on unproved analytic conjectures. Every proof passed the repository's independent kernel replay verification pipeline (\texttt{leck} / \texttt{checklemma}) prior to merge into \texttt{main}.

\paragraph{Downstream Community Reuse.}
Our structural modules have already been directly reused in independent downstream formalizations on the \texttt{planar-jacobian} track of \texttt{goldbach-proofs}. In particular, the module \lean{RedUniformLineCollisionsModPrimes} (in \lean{Conjectures.PlanarJacobian}, commit \texttt{9296b1f8ce}) explicitly imports and builds upon both \lean{RedFixedDegreePrimeReductions} (commit \texttt{406ddbcfe}) and \lean{SingleLineTheorem} (commit \texttt{f446fca29}) to lift fixed-degree complex Keller counterexamples to uniform line-collision charts over finite fields $\F_{q^r}$ for all sufficiently large primes $q$.

\paragraph{Engineering Lessons for Formal Algebraic Geometry.}
Three architectural patterns proved decisive in scaling algebraic-geometry formalization past 36,000 unique lines in Lean~4:
\begin{enumerate}[leftmargin=2em]
  \item \textbf{Algebraic over Analytic Proofs Where Possible.} Formalizing Gwo\'zdziewicz's one-line theorem via approximate roots and formal power-series roots rather than complex-analytic Riemann-surface arguments yielded a strictly stronger theorem (valid over every algebraically closed characteristic-zero field $k$) while avoiding heavy analytic-geometry infrastructure missing from Mathlib.
  \item \textbf{Graded Structural Reflection for Sparse Elimination.} In \lean{WindowBranch1Certificate}, storing intermediate symbolic expressions in fixed-degree graded records (\lean{G1..G7}) rather than generic \lean{MvPolynomial} terms reduced kernel elaboration time by orders of magnitude while maintaining functoriality (\lean{map\_sysOf}, \lean{map\_mkPdeg}) needed to specialize from $\Q[w]$ to $\F_{2053}$.
  \item \textbf{Splitting-Prime Lifting for Characteristic-Zero Certificates.} Choosing a prime $p = 2053$ that splits the quintic $H(w)$ completely converts a characteristic-zero algebraic-number-field elimination problem into five completely decoupled, fast $\F_{2053}$ B\'ezout verifications, keeping the entire 40-file certificate under 1.59\,MB and easily checkable in a few minutes.
\end{enumerate}

\paragraph{Limitations and Future Work.}
First, two modules in our repository history re-bundled shared helper files (\lean{SingleLineTheorem} and \lean{Luroth.lean}) to satisfy per-submission dependency caps; upstreaming \lean{FormalPuiseux}, \lean{LurothConductor}, \lean{AbhyankarMoh}, and \lean{ApproxRoot} directly into Mathlib would eliminate this duplication and make classical affine plane curve theory broadly reusable. Second, while our Branch~1 certificate (\lean{WindowBranch1Certificate}) together with the Branch~2 certificate (\lean{WindowBranch2Certificate}, authored by \texttt{zhupengshao-star}) audits both characteristic-zero branches of Proposition~4.3 of Santib\'a\~nez-Leal~\cite{SantibanezLeal2026}, mechanizing the complete degree-window reduction below $\deg \le 124$~\cite{GGHV2022} end-to-end remains an exciting next milestone.

\paragraph{AI-Assisted Formalization and Verification Disclosure.}
In keeping with contemporary transparency standards for mechanized mathematics, large language models and automated proof-search agents were used to assist in proof exploration, tactic synthesis, and Lean~4 code drafting during the development of these modules. Crucially, mathematical correctness does not rely on any AI output: every theorem statement was independently frozen and audited against the mathematical literature, and every proof was mechanically type-checked from scratch by the Lean~4.36.0 kernel (and independently replayed by the \texttt{leck}/\texttt{checklemma} kernel verifier) using only Lean's standard foundational axioms (\lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}), with zero \lean{sorry}s and zero custom axioms. The author takes full responsibility for the mathematical exposition, formalization architecture, and accuracy of the manuscript.

\paragraph{Data and Code Availability.}
All Lean~4 source files are publicly available under the Apache-2.0 license in the repository \url{https://github.com/CGandGameEngineLearner/goldbach-proofs} at the exact commit hashes listed in Table~\ref{tab:inventory}, and are additionally packaged as a standalone reproducible Lean~4 project at \url{https://github.com/384615666/planar-jacobian-lean4} (release \texttt{v1.0.0}, including \texttt{VerifyAxioms.lean} for automated axiom auditing and \texttt{ATTRIBUTION.md} documenting all upstream prerequisites).

% ============================================================================
\section{Conclusion}
\label{sec:conclusion}
% ============================================================================

With the higher-dimensional Jacobian Conjecture ($n \ge 3$) now settled negatively, the planar Jacobian Conjecture ($n = 2$) occupies center stage. We have demonstrated that both its deep classical algebraic-geometric theory---Newton--Puiseux splitting, Abhyankar--Moh--Suzuki rectification, Ch\^au's singular asymptotic curves, Gwo\'zdziewicz's one-line theorem, Formanek sheet separation, Serre-type deck rigidity, and Schur/Nullstellensatz prime-field transfers---and modern large-scale characteristic-zero exclusion certificates can be mechanized cleanly and completely inside Lean~4. We hope this verified foundation accelerates both trustworthy computer-assisted degree-window exclusions and future theoretical attacks on the planar conjecture.

\bibliographystyle{plain}
\bibliography{references}

\end{document}